\documentclass[11pt]{article}
\usepackage[margin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={A sharp lower bound for word-order optimality on the three-constituent permutohedron},pdfauthor={Su xinping}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\one}{\mathbf{1}}
\DeclareMathOperator{\Sym}{Sym}
\title{A sharp lower bound for word-order optimality on the three-constituent permutohedron}
\author{Su xinping\\[2pt]\small ORCID: \href{https://orcid.org/0009-0000-5308-3012}{0009-0000-5308-3012}}
\date{8 December 2026}

\begin{document}
\maketitle
\begin{abstract}
Ferrer-i-Cancho asked whether the swap-distance optimality index
$\Omega$ for three constituents can fall below $-3/2$ when four or more
orders have positive probability. We prove $\Omega\geq -3/2$ for every
distribution for which the index is defined. The proof expresses a
weight assignment on the six-cycle as a nonnegative combination of nested
indicator functions. A single reference arrangement then reduces the
bound to inequalities for pairs of nested subsets. A family of assignments
with two smaller weights on opposite vertices attains the bound at each of the
support sizes four, five, and six.
\end{abstract}


\section{Introduction}
For a subject (S), verb (V), and object (O), the six linear orders form a
cycle whose edges represent swaps of adjacent constituents. In cyclic order
the vertices are
\[
\mathrm{SVO},\quad\mathrm{SOV},\quad\mathrm{OSV},\quad
\mathrm{OVS},\quad\mathrm{VOS},\quad\mathrm{VSO}.
\]
The shortest-path distance on the cycle counts the fewest adjacent swaps
between two orders. Franco-S\'anchez, Mart\'{\i}-Llobet, and Ferrer-i-Cancho
used the mean of this distance to study word-order variation~\cite{franco}.
Ferrer-i-Cancho normalized this mean against a baseline that randomly
reassigns the same probabilities to the six orders~\cite[Section~II.1]{ferrer}.
The resulting index $\Omega$ is negative when the observed mean exceeds
the shuffled mean. Its lower endpoint quantifies how far a distribution
can lie beyond that baseline on the same normalized scale.

Appendix~B.3 of~\cite{ferrer} treats the cases of two or three positive
probabilities and explains how to obtain values arbitrarily close to
$-3/2$ with four, five, or six. It asks whether smaller values can occur
with more than three positive probabilities. We prove the lower bound
and show it is attained at each of those three support sizes.

Identify the vertices with $V=\{0,1,\ldots,5\}$ in the displayed order
and set $d(u,v)=\min\{|u-v|,6-|u-v|\}$. For weights
$p=(p_u)_{u\in V}$ with $p_u\geq 0$, put
\[
 D(p)=\sum_{u,v\in V}p_up_v d(u,v),\quad
 L(p)=\min_{\sigma\in\Sym(V)}D(\sigma p),\quad
 R(p)=\frac{1}{6!}\sum_{\sigma\in\Sym(V)}D(\sigma p),
\]
where $(\sigma p)_u=p_{\sigma^{-1}(u)}$. For a probability distribution,
$D$ is the expected distance between two independent draws from $p$.
The permutations in $L$ and $R$ reassign the six weights to the six
vertices. All three quantities are homogeneous of degree two in $p$.
The index is $\Omega(p)=(R(p)-D(p))/(R(p)-L(p))$ when $R(p)>L(p)$.
If $R=L$, every rearrangement attains the same value and the quotient
has zero denominator.

\begin{theorem}\label{thm:bound}
For every nonnegative assignment $p$ on $V$,
\[
                    2D(p)+3L(p)\leq 5R(p).
\]
Consequently $\Omega(p)\geq -3/2$ whenever the index is defined.
For each $m\in\{4,5,6\}$, the minimum over distributions of support
size $m$ with defined index is $-3/2$.
\end{theorem}

\section{A bound for nested subsets}
Write $H(A,B)=\sum_{u\in A,v\in B}d(u,v)$.
Fix the vertex order $(0,1,5,2,4,3)$, and let $I_i$ consist of its
first $i$ vertices. This one order supplies a reference assignment
for all subset sizes simultaneously. Assigning descending weights in
this order gives the same arrangement as in~\cite[Corollary~C.7]{ferrer}.
We use its energy as an upper bound on $L$ and establish the desired
estimate by comparing its nested prefixes with those of the given
assignment.

\begin{lemma}\label{lem:finite}
If $A\subseteq B\subseteq V$, $|A|=i$, $|B|=j$, and $1\leq i\leq j$,
then
\begin{equation}\label{eq:finite}
        2H(A,B)+3H(I_i,I_j)\leq 9i(j-1).
\end{equation}
\end{lemma}

\begin{proof}
For $i\leq j$, let $M_{ij}$ be the largest possible $H(A,B)$ with these
sizes and let $W_{ij}=H(I_i,I_j)$. The entries in each cell of
Table~\ref{tab:sums} are ordered by $j=i,\ldots,6$. To recover the
maxima, for each $j$-subset $B$ compute
$h_B(u)=\sum_{v\in B}d(u,v)$ for $u\in B$. The best $i$-subset of
that $B$ has the $i$ largest values of $h_B$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rlll@{}}
\hline
$i$ & $M_{ij}$ & $W_{ij}$ & $9i(j-1)-2M_{ij}-3W_{ij}$ \\
\hline
1 & $0,3,5,7,8,9$ & $0,1,2,4,6,9$ & $0,0,2,1,2,0$ \\
2 & $6,9,12,16,18$ & $2,5,8,13,18$ & $0,3,6,1,0$ \\
3 & $12,18,23,27$ & $8,14,20,27$ & $6,3,2,0$ \\
4 & $24,30,36$ & $20,28,36$ & $0,0,0$ \\
5 & $36,45$ & $36,45$ & $0,0$ \\
6 & $54$ & $54$ & $0$ \\
\hline
\end{tabular}
\caption{Nested-subset distance sums and their slack in \eqref{eq:finite}.}
\label{tab:sums}
\end{table}
The calculation can also be checked by hand using $\sum_{v\in V}d(u,v)=9$.
Complementation gives
$H(A,B)=9(i+j-6)+H(V\setminus B,V\setminus A)$.
$M_{i6}=9i$, and $M_{1j}$ is the sum of the $j-1$ largest
of $3,2,2,1,1$. This leaves $(i,j)=(2,2),(2,3),(2,4),(3,3)$.
For two inner vertices at mutual distance $r=1,2,3$, the multisets
of their total distances to each of the four remaining vertices are,
respectively, $(3,3,5,5)$, $(2,4,4,4)$, and $(3,3,3,3)$.
Adding the $j-2$ largest entries to $2r$ gives the three required
two-vertex maxima. For three inner vertices the sum over the three
unordered pairs is at most six. If one pair is antipodal, the distances
from the third vertex to that pair sum to three. Otherwise each distance
is at most two. Alternating vertices attain six. The $W_{ij}$ follow by
summing the distances in the fixed prefixes. All slacks are nonnegative.
\end{proof}

\section{Proof of the bound and sharpness}
\begin{proof}[Proof of Theorem~\ref{thm:bound}]
Order the vertices so that their weights satisfy
$s_1\geq\cdots\geq s_6\geq s_7=0$, breaking ties arbitrarily.
Let $A_i$ be the first $i$ vertices and let $t_i=s_i-s_{i+1}$.
Then $p=\sum_{i=1}^{6}t_i\one_{A_i}$. With
$F((A_i))=\sum_{i,j=1}^6 t_it_jH(A_i,A_j)$, bilinearity gives
$D(p)=F((A_i))$. Assigning $s_i$ to the $i$th vertex of the fixed
reference order makes $L(p)\leq F((I_i))$.

For a uniform permutation $\sigma$ and $i\leq j$, the ordered pairs
in $A_i\times A_j$ comprise $i$ diagonal pairs and $i(j-1)$ pairs
of distinct vertices. Each distinct pair maps to a uniformly random
ordered pair of distinct vertices. Its mean distance is $9/5$.
It follows that
\[
  \mathbb E\,H(\sigma A_i,\sigma A_j)=\tfrac95 i(j-1),\qquad
  R(p)=\mathbb E\,F((\sigma A_i)).
\]
Multiply \eqref{eq:finite} by $t_i^2$ for $i=j$ and by $2t_it_j$ for
$i<j$, and sum. Symmetry of $H$ and nonnegativity of the multipliers give
$2D(p)+3L(p)\leq 2F((A_i))+3F((I_i))\leq5R(p)$.
For $R>L$, division by $2(R-L)$ gives the asserted lower bound.

For sharpness let $u,v$ be distinct and take
$p=c\one-a e_u-b e_v$, where $\one$ is the all-ones vector,
$e_u$ is the unit vector at $u$, and $0<a,b\leq c$.
Put $K=54c^2-18c(a+b)$. The constant row sum of the distance matrix
and its zero diagonal give
\[
         D(p)=K+2ab\,d(u,v).
\]
Under rearrangement, the two marked vertices can occupy any distinct
positions, even if their weights are equal. The minimum distance is one,
the mean is $9/5$, and the antipodal distance is three. Hence for
antipodal $u,v$,
\[
  L=K+2ab,\quad R=K+\tfrac{18}{5}ab,\quad D=K+6ab,\qquad
  \Omega=\frac{(9/5)-3}{(9/5)-1}=-\tfrac32.
\]
In particular $R-L=8ab/5>0$. The choices
$(c,a,b)=(1,1,1),(2,2,1),(3,2,1)$ have respectively four, five, and
six positive weights. Division by their total mass preserves the quotient
and gives the desired distributions.
\end{proof}

\paragraph{Formal verification.}
The accompanying files use Lean 4.36.0 and mathlib v4.36.0. In the
\texttt{WordOrder} namespace, \texttt{distance\_is\_shortest} verifies
the adjacent-swap metric. The theorem \texttt{random\_mean\_eq} gives
$R$ as the mean over all 720 permutations.
The theorem \texttt{core\_bound} proves the denominator-free inequality
for nonnegative real weights. The theorem
\texttt{sharp\_minimum} identifies the attained minimum on each of the
three support classes. The package includes a single-file proof, a modular
project, and commands for checking the theorems and their axiom dependencies.

\paragraph{Contributions.}
The initial layer-decomposition argument and finite Lean certificate were
supplied by the author from a Jarvis-assisted investigation. OpenAI's Codex
assisted with the sharpness argument, Lean formalization, verification,
and preparation of the manuscript.


\begin{thebibliography}{9}
\bibitem{franco}
V. Franco-S\'anchez, A. Mart\'{\i}-Llobet, and R. Ferrer-i-Cancho,
Swap distance minimization beyond entropy minimization in word order variation,
\emph{Journal of Quantitative Linguistics} \textbf{33} (2026), 305--353.
\href{https://doi.org/10.1080/09296174.2025.2585611}{doi:10.1080/09296174.2025.2585611}.
\bibitem{ferrer}
R. Ferrer-i-Cancho, How to measure the optimality of word or gesture order
with respect to the principle of swap distance minimization, arXiv preprint,
version 7 (2026).
\href{https://arxiv.org/abs/2604.01938v7}{arXiv:2604.01938v7}.
\end{thebibliography}
\end{document}